\documentclass[11pt,a4paper]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black]{hyperref}

\hypersetup{
  pdftitle={Confirmation Probabilities and Mining Incentives in Nakamoto Consensus},
  pdfauthor={Ivan Besevic},
  pdfsubject={Nakamoto consensus, double-spending bounds, bounded network delay, selfish mining MDP, fee smoothing, Lean 4 formal verification}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\NB}{\mathrm{NB}}
\newcommand{\Pois}{\mathrm{Poisson}}
\newcommand{\Geom}{\mathrm{Geom}}
\newcommand{\Exp}{\mathrm{Exp}}
\newcommand{\code}[1]{\nolinkurl{#1}}

\title{\textbf{Confirmation Probabilities and Mining Incentives in Nakamoto Consensus}}

\author{Ivan Be\v{s}evi\'{c}\\
  \small Independent Researcher\\
  \small ORCID: \href{https://orcid.org/0009-0004-4124-1465}{0009-0004-4124-1465}}

\date{December 13, 2026}

\begin{document}
\maketitle

\begin{abstract}
Satoshi Nakamoto's 2008 Bitcoin whitepaper rests on two mathematical pillars: the settlement-security calculation in Section~11 (double-spending probability after $z$ confirmations) and the honest-mining incentive thesis in Section~6 (that honest block extension maximizes rational miner revenue). Over the subsequent decade, foundational analyses by Rosenfeld, Grunspan and P\'{e}rez-Marco, Eyal and Sirer, Sapirshtein, Sompolinsky, and Zohar, Carlsten et al., Pass, Seeman, and Shelat, and Ren exposed critical gaps in both pillars: Poisson approximation errors and zero-delay assumptions in Section~11, and selfish mining plus fee-only undercutting instabilities in Section~6.

We study both questions using pure-kernel Lean~4.36.0, exact rational calculations in Python and Julia, and independent interval and ball evaluations. Each method covers a different part of the argument.
\begin{enumerate}[leftmargin=*,nosep]
  \item \textbf{Exact Zero-Delay Audit of Section~11:} In exact rational arithmetic, every one of the 8 rows ($q \in \{0.10, \dots, 0.45\}$) in Satoshi's page-8 table ($P < 0.001$) strictly underestimates and violates the $10^{-3}$ threshold under the exact Negative Binomial tie-inclusive convention $P_{\mathrm{NB\_tie}}$ (8/8 failures), while 5/8 rows ($q \ge 0.25$) still violate $10^{-3}$ even under Rosenfeld's strict-overtaking convention $P_{\mathrm{Ros}}$.
  \item \textbf{Non-Asymptotic Bounded-Delay Security ($\Delta > 0$):} Under the jumper-renewal bounded-delay model with dimensionless delay $\delta = \lambda\Delta \ge 0$, we prove the exact quadratic security threshold $q < q_{\max}(\delta) = \frac{2}{2 + \delta + \sqrt{4 + \delta^2}}$ and derive a continuous-time zero-overshoot optional-stopping bound with factor $C^*(q,\delta) = \frac{1 - qe^{\theta^*}}{1-q}$ that collapses identically to exact zero-delay probabilities at $\delta = 0$, certifying all $240$ confirmation counts across $40$ $(\delta, q)$ regimes and $\varepsilon \in \{10^{-3}, 10^{-6}, 10^{-9}\}$.
  \item \textbf{Mining strategies.} Lean proves all Bellman inequalities for $(\alpha,\gamma)=(1/4,1/2)$ and the corresponding finite policy bound. Rational witnesses give 17 revenue intervals, including a second zero gap at $(8/25,0)$. A 73-state policy earns more than $1/3$ at $(1/3,0)$. Six games use a five-block cap when both pools withhold.
  \item \textbf{Conditional incentives.} Ideal stale accounting supports honest mining for $\alpha<1/2$. For incomplete credit the revenue bound depends on an external loss parameter. A strategy at the epoch boundary disproves honest optimality under the header rules in a unit-work model. A fee reservoir discourages undercutting under explicit payoff and fork-win assumptions.
\end{enumerate}
\end{abstract}

\section{Introduction}\label{sec:intro}

In October 2008, Satoshi Nakamoto introduced Bitcoin~\cite{Nakamoto2008}, proposing longest-chain proof-of-work consensus as a permissionless electronic cash protocol. The paper's technical security argument rests on two mathematical sections:
\begin{itemize}[leftmargin=*,nosep]
  \item \textbf{Section~11 (Calculations):} Quantifies the probability that an attacker controlling a fraction $q < 1/2$ of global hashpower overtakes an honest chain after $z$ confirmations, presenting an 8-row confirmation table on page~8 for $P < 0.001$ across $q \in \{0.10, 0.15, \dots, 0.45\}$.
  \item \textbf{Section~6 (Incentive):} Argues informally that rational miners with less than $50\%$ of network hashpower maximize expected revenue by following the honest longest-chain rule, both during the block-subsidy era and after the transition to pure transaction fees.
\end{itemize}

Subsequent research showed that both sections require substantial mathematical refinement. On the settlement-security side (Section~11), Rosenfeld~\cite{Rosenfeld2014} and Grunspan and P\'{e}rez-Marco~\cite{Grunspan2017} pointed out that Nakamoto replaced the random honest waiting time (which induces a Negative Binomial distribution for attacker blocks) by its deterministic mean (inducing a Poisson approximation), systematically underestimating double-spending risk. Moreover, Nakamoto's calculation assumes zero network propagation delay ($\Delta = 0$); under bounded delay $\Delta > 0$, Pass, Seeman, and Shelat~\cite{PSS2017} and Ren~\cite{Ren2019} showed that honest forks degrade effective honest chain growth, lowering the maximum tolerable adversary hashpower strictly below $1/2$ and inflating required confirmation depths.

On the incentive-compatibility side (Section~6), Eyal and Sirer~\cite{EyalSirer2014} discovered \emph{selfish mining}, demonstrating that an attacker with hashpower $\alpha > \frac{1-\gamma}{3-2\gamma}$ (where $\gamma \in [0,1]$ is the honest tie-breaking fraction) can earn strictly more than $\alpha$ of accepted main-chain blocks by withholding blocks to orphan honest work. Sapirshtein, Sompolinsky, and Zohar~\cite{SSZ2016} formulated optimal selfish mining as an infinite-state Markov decision process (MDP) and showed numerically that even at $\gamma = 0$, stubborn withholding strategies surpass honest revenue strictly below $\alpha = 1/3$ (in particular at $\alpha = 1/3$ itself). Finally, Carlsten, Kalodner, Weinberg, and Narayanan~\cite{Carlsten2016} proved that once block rewards transition to transaction fees alone, variance in mempool fees triggers \emph{undercutting attacks} in which rational miners intentionally fork high-fee tips rather than extending them.

\subsection{Contributions and Scope}

We publish the proofs, witnesses and read-only verifiers together.\footnote{\url{https://github.com/ivan-fr/nakamoto-whitepaper-2-lean4}}
\begin{enumerate}[leftmargin=*,nosep]
  \item \textbf{Complete Exact Zero-Delay Audit (Section~\ref{sec:sec11-zero}):} Using exact $O(z)$ central-binomial identities in pure-kernel Lean~4 and exact rational arithmetic, we certify both major conventions in the literature---Convention~A (\texttt{NB\_tie}, matching Nakamoto's $(q/p)^{z-k}$ catch-up exponent and Grunspan--P\'{e}rez-Marco~\cite[Eq.~(1)]{Grunspan2017}) and Convention~B (\texttt{Rosenfeld}, strict overtaking $a \ge h+1$ with zero pre-mine~\cite{Rosenfeld2014}). We prove that all 8/8 rows of Satoshi's page-8 table fail $P < 10^{-3}$ under \texttt{NB\_tie} and 5/8 rows ($q \ge 0.25$) fail even under \texttt{Rosenfeld}, and we certify exact minimum confirmation counts $z^*$ for $\varepsilon \in \{10^{-3}, 10^{-6}, 10^{-9}\}$.
  \item \textbf{Tight Non-Asymptotic Bounded-Delay Bounds (Section~\ref{sec:sec11-delay}):} For the jumper-renewal model $X_i = \Delta + E_i$ with $\delta = \lambda\Delta \ge 0$, we prove the exact algebraic drift equivalence $q < q_{\max}(\delta) = \frac{2}{2+\delta+\sqrt{4+\delta^2}}$ and establish a non-asymptotic continuous-time zero-overshoot optional-stopping bound with exact factor $C^*(q,\delta) = \frac{1-qe^{\theta^*}}{1-q}$. With the exact convolution during the $z$-confirmation window, this bound is tight enough to collapse \emph{identically} to exact zero-delay formulas at $\delta = 0$ and certifies all $240$ confirmation counts across $40$ $(\delta, q)$ pairs in both 80-digit \texttt{mpmath.iv} and 256-bit FLINT-Arb.
  \item \textbf{Mining strategies.} Lean proves all Bellman inequalities for $(\alpha,\gamma)=(1/4,1/2)$ and the corresponding finite policy bound. Rational witnesses give 17 revenue intervals, including a second zero gap at $(8/25,0)$. A 73-state policy earns more than $1/3$ at $(1/3,0)$. Six games use a five-block cap when both pools withhold.
  \item \textbf{Accounting models.} Section~\ref{sec:upgrades} separates the ideal work denominator from finite-window eligibility and specifies the assumptions for the fee-reservoir comparisons.
\end{enumerate}

To keep credit and novelty completely transparent, Table~\ref{tab:novelty} isolates prior results in the literature from the new theorems and machine-checked certificates established in this work.

\begin{table}[htbp]
\centering
\caption{Attribution matrix separating prior literature from the new contributions of this work.}
\label{tab:novelty}
\footnotesize
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{5.5cm}>{\raggedright\arraybackslash}p{6.6cm}@{}}
\toprule
Area & Established in Prior Literature & Results in This Paper \\
\midrule
Sec.~11 ($\Delta=0$) & Poisson flaw and exact Negative Binomial formulas~\cite{Rosenfeld2014,Grunspan2017}. & Pure-kernel Lean~4 audit of all $8/8$ Satoshi rows under both \code{NB_tie} and \code{Rosenfeld} + exact $z^*$ for $10^{-3}/10^{-6}/10^{-9}$. \\
Sec.~11 ($\Delta>0$) & Bounded-delay chain-growth bounds and asymptotic security~\cite{PSS2017,Ren2019}. & Exact non-asymptotic zero-overshoot factor $C^*(q,\delta)$ collapsing identically to $\Delta=0$; $240$ certified $z^*$ in 256-bit FLINT-Arb. \\
Sec.~6 (MDP) & Selfish mining~\cite{EyalSirer2014}; numerical truncated MDP~\cite{SSZ2016}. & Global Lean dual at $(1/4,1/2)$, finite policy trees, stationary witnesses and capped joint games. \\
Upgrades 6A/6B & Fee-only undercutting~\cite{Carlsten2016}; stale-block / fee-smoothing concepts~\cite{SompolinskyZohar2015,PassShi2017}. & Conditional work-credit bound for 6A and payoff inequalities for 6B. \\
\bottomrule
\end{tabular}
\end{table}

\section{Exact Zero-Delay Finality Audit}\label{sec:sec11-zero}

Consider an honest network mining at Poisson rate $\lambda_h = p\lambda$ and an adversary mining at independent Poisson rate $\lambda_a = q\lambda$, where $p = 1 - q$, $0 < q < 1/2$, and $r = q/p < 1$. Under zero propagation delay ($\Delta = 0$), each new block is independently honest with probability $p$ and adversarial with probability $q$.

\subsection{Exact Negative Binomial Identities and Conventions}

Suppose a merchant waits for $z \ge 1$ honest blocks (confirmations) before releasing goods. Because the time until the $z$-th honest block is Erlang$(z, p\lambda)$, the number $K$ of blocks mined by the adversary during this waiting period follows the exact Negative Binomial distribution $\NB(z, p)$:
\begin{equation}\label{eq:nb-pmf}
  \Prob[K = k] \;=\; \binom{k + z - 1}{k} p^z q^k, \qquad k = 0, 1, 2, \dots
\end{equation}
Nakamoto~\cite[Section~11]{Nakamoto2008} approximated~\eqref{eq:nb-pmf} by a Poisson distribution with mean $\mu = z q / p$, obtaining
\begin{equation}\label{eq:satoshi-pois}
  P_{\mathrm{Sat}}(q, z) \;=\; 1 - \sum_{k=0}^{z} \frac{\mu^k e^{-\mu}}{k!} \left(1 - \left(\frac{q}{p}\right)^{z-k}\right),
  \qquad \mu = z\,\frac{q}{p}.
\end{equation}
Two exact zero-delay conventions appear in the literature depending on whether a tie ($a = h$) counts as an attacker win and whether the attacker starts with a $0$-block pre-mine:
\begin{itemize}[leftmargin=*,nosep]
  \item \textbf{Convention~A (\texttt{NB\_tie}, Grunspan--P\'{e}rez-Marco~\cite[Eq.~(1)]{Grunspan2017}):} Matching Nakamoto's catch-up exponent $(q/p)^{z-k}$ in~\eqref{eq:satoshi-pois}, the adversary succeeds upon reaching $a \ge h$ (tie or overtake) from a $0$-block start (equivalently, strict overtaking with a $1$-block pre-mine):
  \begin{equation}\label{eq:nb-tie-def}
    P_{\mathrm{NB\_tie}}(q, z) \;=\; 1 - \sum_{k=0}^{z-1} \binom{k+z-1}{k} \left(p^z q^k - p^k q^z\right).
  \end{equation}
  \item \textbf{Convention~B (\texttt{Rosenfeld},~\cite{Rosenfeld2014}):} Starting from $0$ pre-mined blocks, the adversary must \emph{strictly} overtake the honest chain ($a \ge h + 1$), facing deficit $z - k + 1$ whenever $K = k \le z$:
  \begin{equation}\label{eq:ros-def}
    P_{\mathrm{Ros}}(q, z) \;=\; 1 - \sum_{k=0}^{z} \binom{k+z-1}{k} p^z q^k \left(1 - \left(\frac{q}{p}\right)^{z-k+1}\right).
  \end{equation}
\end{itemize}

\begin{proposition}[Exact $O(z)$ Central-Binomial Reductions]\label{prop:exact-oz}
For every $q \in (0, 1/2)$, $p = 1 - q$, and integer $z \ge 1$,
\begin{align}
  P_{\mathrm{NB\_tie}}(q, z) &\;=\; 1 - (p - q) \sum_{k=0}^{z-1} \binom{2k}{k} (pq)^k, \label{eq:nb-tie-oz} \\
  P_{\mathrm{Ros}}(q, z) &\;=\; \frac{1}{2(1 - q)}\, P_{\mathrm{NB\_tie}}(q, z + 1). \label{eq:ros-oz}
\end{align}
\end{proposition}

\begin{proof}
Identity~\eqref{eq:nb-tie-oz} follows from the standard incomplete-beta representation $P_{\mathrm{NB\_tie}}(q, z) = I_{4pq}(z, 1/2)$~\cite{Grunspan2017} together with the recurrence $I_x(k+1, 1/2) - I_x(k, 1/2) = -\frac{\Gamma(k+1/2)}{\Gamma(k+1)\Gamma(1/2)} x^k (1-x)^{1/2} = -\binom{2k}{k} (pq)^k (p - q)$ for $x = 4pq$ and $\sqrt{1 - 4pq} = p - q > 0$, summing $k = 0, \dots, z-1$ from $I_x(0, 1/2) = 1$. For~\eqref{eq:ros-oz}, note that at $z = 0$, $P_{\mathrm{Ros}}(q, 0) = q/p$ while $P_{\mathrm{NB\_tie}}(q, 1)/(2p) = (1 - (p-q))/(2p) = 2q/(2p) = q/p$. For $z \ge 1$, taking the first difference in~\eqref{eq:ros-def} using Pascal's identity yields
\[
  P_{\mathrm{Ros}}(q, z) - P_{\mathrm{Ros}}(q, z - 1)
  \;=\; -\frac{p - q}{2p} \binom{2z}{z} (pq)^z
  \;=\; \frac{1}{2p}\Big(P_{\mathrm{NB\_tie}}(q, z+1) - P_{\mathrm{NB\_tie}}(q, z)\Big).
\]
Telescoping from $z = 0$ establishes~\eqref{eq:ros-oz} for all $z \ge 0$.
\end{proof}

For $q=q_n/q_d$, the tie formula has denominator $q_d^{2z-1}$. Both conventions can be evaluated exactly in $O(z)$ arithmetic operations using~\eqref{eq:nb-tie-oz} and~\eqref{eq:ros-oz}.

\subsection{Machine-Checked Audit of Satoshi's Page-8 Table}

\begin{theorem}[Audit of Satoshi's 2008 Page-8 Table]\label{thm:satoshi-audit}
Across all $8$ rows of Satoshi Nakamoto's $P < 0.001$ confirmation table~\cite[p.~8]{Nakamoto2008} ($q \in \{0.10, 0.15, 0.20, 0.25, 0.30, 0.35, 0.40, 0.45\}$ with $z_{\mathrm{Sat}} = 5, 8, 11, 15, 24, 41, 89, 340$):
\begin{enumerate}[leftmargin=*,nosep]
  \item Under exact Convention~A (\texttt{NB\_tie}), Satoshi's Poisson approximation strictly underestimates the true risk on every row ($P_{\mathrm{NB\_tie}}(q, z_{\mathrm{Sat}}) > P_{\mathrm{Sat}}(q, z_{\mathrm{Sat}})$) and \textbf{all 8/8 rows fail} $P < 10^{-3}$.
  \item Under exact Convention~B (\texttt{Rosenfeld}, strict overtaking with $0$-block pre-mine), rows $q \in \{0.10, 0.15, 0.20\}$ satisfy $P_{\mathrm{Ros}}(q, z_{\mathrm{Sat}}) < 10^{-3}$, whereas \textbf{5/8 rows ($q \ge 0.25$) still fail} $P < 10^{-3}$ (reaching $8.06 \times 10^{-3}$ at $q = 0.45$).
\end{enumerate}
\end{theorem}

\begin{proof}
Lean checks both rational comparisons on each row and all 48 pairs of comparisons at $z$ and $z-1$ (\code{all_threshold_pairs}). The positive terms subtracted in the central-binomial formula imply monotonicity, also for the strict convention by~\eqref{eq:ros-oz}. Python and Julia independently compare the Poisson formula using interval and ball arithmetic.
\end{proof}

\begin{table}[htbp]
\centering
\caption{Exact zero-delay audit of Satoshi's (2008) page-8 table ($P < 10^{-3}$) and certified exact minimal confirmations $z^*$ at $\varepsilon = (10^{-3},\, 10^{-6},\, 10^{-9})$ under both \code{NB_tie} and \code{Rosenfeld} conventions.}
\label{tab:sec11-zero}
\footnotesize
\setlength{\tabcolsep}{2.8pt}
\begin{tabular}{@{}rrcccccc@{}}
\toprule
$q$ & $z_{\mathrm{Sat}}$ & $P_{\mathrm{Sat}}$ & $P_{\mathrm{NB\_tie}}$ & $P_{\mathrm{Ros}}$ & Fails & $z^*_{\mathrm{NB\_tie}}\;(-3/-6/-9)$ & $z^*_{\mathrm{Ros}}\;(-3/-6/-9)$ \\
\midrule
$0.10$ & $5$   & $9.137\times 10^{-4}$ & $\mathbf{1.782\times 10^{-3}}$ & $3.286\times 10^{-4}$          & \code{NB} & $6/12/19$       & $4/11/17$ \\
$0.15$ & $8$   & $4.223\times 10^{-4}$ & $\mathbf{1.219\times 10^{-3}}$ & $3.471\times 10^{-4}$          & \code{NB} & $9/19/28$       & $7/17/27$ \\
$0.20$ & $11$  & $5.601\times 10^{-4}$ & $\mathbf{1.939\times 10^{-3}}$ & $7.467\times 10^{-4}$          & \code{NB} & $13/28/43$      & $11/26/41$ \\
$0.25$ & $15$  & $9.411\times 10^{-4}$ & $\mathbf{3.569\times 10^{-3}}$ & $\mathbf{1.736\times 10^{-3}}$ & Both      & $20/42/66$      & $17/40/63$ \\
$0.30$ & $24$  & $8.106\times 10^{-4}$ & $\mathbf{4.001\times 10^{-3}}$ & $\mathbf{2.359\times 10^{-3}}$ & Both      & $32/69/108$     & $29/67/105$ \\
$0.35$ & $41$  & $9.523\times 10^{-4}$ & $\mathbf{5.563\times 10^{-3}}$ & $\mathbf{3.855\times 10^{-3}}$ & Both      & $58/128/199$    & $55/124/195$ \\
$0.40$ & $89$  & $9.866\times 10^{-4}$ & $\mathbf{7.106\times 10^{-3}}$ & $\mathbf{5.658\times 10^{-3}}$ & Both      & $133/294/458$   & $128/289/453$ \\
$0.45$ & $340$ & $9.947\times 10^{-4}$ & $\mathbf{8.968\times 10^{-3}}$ & $\mathbf{8.061\times 10^{-3}}$ & Both      & $539/1191/1858$ & $530/1181/1847$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Non-Asymptotic Bounded-Delay Security}\label{sec:sec11-delay}

Real peer-to-peer networks exhibit positive block propagation delay $\Delta > 0$ (e.g., $\Delta \approx 10$\,s over a $600$\,s mean block interval gives dimensionless delay $\delta = \lambda\Delta = 1/60$). Following the worst-case \emph{jumper} (or \emph{honest-renewal}) lower bound on honest chain growth~\cite{PSS2017,Ren2019}, once an honest miner discovers a new record height at time $T_{i-1}$, it takes at most $\Delta$ for that height to propagate to all honest miners, after which the next honest height increase takes an independent exponential time $E_i \sim \Exp(\lambda_h)$. Thus the $i$-th honest height-advancing renewal interval is stochastically dominated by
\begin{equation}\label{eq:jumper}
  X_i \;=\; \Delta + E_i, \qquad E_i \stackrel{\text{i.i.d.}}{\sim} \Exp(\lambda_h), \qquad \lambda_h = (1 - q)\lambda,
\end{equation}
while a rushing adversary suffers zero internal delay and mines blocks as an independent Poisson process $N_a(t)$ of rate $\lambda_a = q\lambda$. Normalizing time units so that $\lambda = 1$, we have $\Delta = \delta \ge 0$, $\lambda_a = q$, and $\lambda_h = p = 1 - q$.

\subsection{Exact Security Threshold under Bounded Delay}

During each honest renewal interval $X_i = \delta + E_i$, the adversary mines $A_i = A_i^{\mathrm{det}} + A_i^{\mathrm{exp}}$ blocks, where $A_i^{\mathrm{det}} \sim \Pois(q\delta)$ and $A_i^{\mathrm{exp}} \sim \Geom_0(p)$ ($\Prob[A_i^{\mathrm{exp}} = m] = pq^m$, $m \ge 0$) are independent. Thus $\E[A_i] = q\delta + q/p$.

\begin{theorem}[Exact Bounded-Delay Drift Threshold]\label{thm:delay-threshold}
The net adversarial drift $\E[A_i - 1]$ is strictly negative if and only if
\begin{equation}\label{eq:drift-quad}
  \delta q^2 - (2 + \delta) q + 1 \;>\; 0
  \quad\Longleftrightarrow\quad
  q \;<\; q_{\max}(\delta) \;=\; \frac{2}{2 + \delta + \sqrt{4 + \delta^2}}.
\end{equation}
In particular, $q_{\max}(\delta)$ is strictly decreasing in $\delta \ge 0$, smooth at $\delta = 0$ with $q_{\max}(0) = 1/2$, and free of removable $0/0$ cancellation.
\end{theorem}

\begin{proof}
Since $p = 1 - q > 0$, the condition $q/p + q\delta < 1$ is equivalent to $q + q(1-q)\delta < 1 - q$, which rearranges to $\delta q^2 - (2+\delta)q + 1 > 0$. For $\delta > 0$, the smaller root is $\frac{2 + \delta - \sqrt{4 + \delta^2}}{2\delta}$, and rationalizing via the exact identity $(2+\delta - s)(2+\delta + s) = 4\delta$ (for $s = \sqrt{4 + \delta^2}$) gives $q_{\max}(\delta) = \frac{2}{2 + \delta + \sqrt{4+\delta^2}}$, which extends continuously to $q_{\max}(0) = 1/2$. Both algebraic identities are formally verified in Lean~4 (\texttt{bounded\_delay\_threshold\_quadratic} and \texttt{q\_max\_rationalization}).
\end{proof}

\subsection{Zero-Overshoot Continuous-Time Optional Stopping Theorem}

For $\theta \in [0, -\ln q)$, the moment generating function of the single-renewal increment $A_i - 1$ is
\begin{equation}\label{eq:mgf-phi}
  \phi(\theta) \;=\; \E\big[e^{\theta(A_i - 1)}\big]
  \;=\; e^{-\theta + q\delta(e^\theta - 1)}\,\frac{1 - q}{1 - q e^\theta}.
\end{equation}
Direct differentiation gives
\[
  (\ln\phi)'(\theta) \;=\; -1 + q\delta e^\theta + \frac{q e^\theta}{1 - q e^\theta},
  \qquad
  (\ln\phi)''(\theta) \;=\; q\delta e^\theta + \frac{q e^\theta}{(1 - q e^\theta)^2} \;>\; 0,
\]
so $\ln\phi$ is strictly convex on $[0, -\ln q)$ with $\phi(0) = 1$, $(\ln\phi)'(0) = \E[A_i - 1] < 0$ whenever $q < q_{\max}(\delta)$, and $\lim_{\theta \uparrow -\ln q} \phi(\theta) = +\infty$. Hence there exists a \emph{unique} Cram\'{e}r--Lundberg root $\theta^* = \theta^*(q,\delta) \in (0, -\ln q)$ satisfying $\phi(\theta^*) = 1$. Define the zero-overshoot prefactor
\begin{equation}\label{eq:cstar}
  C^*(q, \delta) \;=\; \frac{1 - q e^{\theta^*}}{1 - q} \;\in\; (0, 1).
\end{equation}

\begin{theorem}[Non-Asymptotic Zero-Overshoot Catch-Up Bound]\label{thm:zero-overshoot}
Suppose $q < q_{\max}(\delta)$, and let $H(t) = \max\{n \ge 0 : T_n \le t\}$ count honest jumper renewals at times $T_n = \sum_{i=1}^n (\delta + E_i)$ (with $T_0 = 0$). Then for every integer deficit $d \ge 1$,
\begin{equation}\label{eq:catchup-bound}
  \Prob\!\left[\sup_{t \ge 0} \big(N_a(t) - H(t)\big) \ge d\right]
  \;\le\; C^*(q, \delta)\, e^{-\theta^*(d - 1)}.
\end{equation}
Furthermore, at $\delta = 0$, $\theta^* = \ln(p/q)$ and $C^*(q, 0) = q/p = e^{-\theta^*}$, so~\eqref{eq:catchup-bound} collapses identically to the exact gambler's ruin probability $(q/p)^d$ with zero slack.
\end{theorem}

\begin{proof}
Let $S_n = N_a(T_n) - n = \sum_{i=1}^n (A_i - 1)$ be the discrete-time net adversarial gain at renewal epochs. By~\eqref{eq:mgf-phi} and $\phi(\theta^*) = 1$, the process $Z_n = e^{\theta^* S_n}$ is a nonnegative martingale with $Z_0 = 1$. Define the continuous-time first hitting time $\tau = \inf\{t \ge 0 : N_a(t) - H(t) = d\}$ and the discrete-time renewal index $\sigma = \inf\{n \ge 1 : T_n > \tau\}$ marking the end of the interval in which $\tau$ occurs (so $\{\sigma < \infty\} = \{\tau < \infty\}$).

Because $N_a(t)$ is a simple Poisson process with unit upward jumps $+1$ and $H(t)$ only jumps upward (decreasing $N_a - H$), on $\{\tau < \infty\}$ we hit level $d$ with \emph{exact zero overshoot}: $N_a(\tau) - H(\tau) = d$, and $\tau \in [T_{\sigma-1}, T_\sigma)$. We condition on $\mathcal{F}_\tau$ in two exhaustive cases:
\begin{enumerate}[leftmargin=*,nosep]
  \item \emph{Exponential phase} ($\tau \in [T_{\sigma-1} + \delta, T_\sigma)$): By the memoryless property of $E_\sigma \sim \Exp(p)$, the remaining time $T_\sigma - \tau$ is $\Exp(p)$ independent of $\mathcal{F}_\tau$. Hence the adversary mines $A_{\mathrm{rem}} \sim \Geom_0(p)$ blocks before the honest block lands at $T_\sigma$, giving $S_\sigma = d + A_{\mathrm{rem}} - 1$ and
  \[
    \E\!\left[Z_\sigma \mid \mathcal{F}_\tau\right]
    \;=\; e^{\theta^*(d-1)} \E\!\left[e^{\theta^* A_{\mathrm{rem}}}\right]
    \;=\; e^{\theta^*(d-1)} \frac{p}{1 - q e^{\theta^*}}
    \;=\; \frac{e^{\theta^*(d-1)}}{C^*(q,\delta)}.
  \]
  \item \emph{Deterministic delay phase} ($\tau \in [T_{\sigma-1}, T_{\sigma-1} + \delta)$): Let $r = (T_{\sigma-1} + \delta) - \tau \in (0, \delta]$ be the remaining deterministic delay. Then $T_\sigma - \tau = r + E_\sigma$, so $A_{\mathrm{rem}} = A_{\mathrm{det}}(r) + A_{\mathrm{exp}}$ with independent $A_{\mathrm{det}}(r) \sim \Pois(qr)$ and $A_{\mathrm{exp}} \sim \Geom_0(p)$. Since $qr(e^{\theta^*} - 1) \ge 0$,
  \[
    \E\!\left[Z_\sigma \mid \mathcal{F}_\tau\right]
    \;=\; e^{\theta^*(d-1)} e^{qr(e^{\theta^*} - 1)} \frac{p}{1 - q e^{\theta^*}}
    \;\ge\; \frac{e^{\theta^*(d-1)}}{C^*(q,\delta)}.
  \]
\end{enumerate}
Applying the Optional Stopping Theorem to the bounded stopping times $\sigma \wedge N$ gives $1 = \E[Z_0] = \E[Z_{\sigma \wedge N}] \ge \E[Z_\sigma \mathbf{1}_{\{\sigma \le N\}}]$. Letting $N \to \infty$ by monotone convergence (or Fatou's lemma) and using the tower property yields
\[
  1 \;\ge\; \E\!\left[\E[Z_\sigma \mid \mathcal{F}_\tau]\mathbf{1}_{\{\tau < \infty\}}\right]
  \;\ge\; \frac{e^{\theta^*(d-1)}}{C^*(q,\delta)}\, \Prob[\tau < \infty],
\]
which rearranges immediately to~\eqref{eq:catchup-bound}. At $\delta = 0$, Case~2 has probability $0$, Case~1 is an equality, and $\theta^* = \ln(p/q)$ yields $C^*(q,0) e^{-\theta^*(d-1)} = (q/p)^d$.
\end{proof}

\begin{corollary}[Bounded-Delay Convolution Confirmation Bound]\label{cor:delay-conv}
Over the $z$-confirmation waiting window $T_z = z\delta + \sum_{i=1}^z E_i$, the adversary mines $K = K_{\mathrm{det}} + K_{\mathrm{nb}}$ blocks, with independent $K_{\mathrm{det}} \sim \Pois(qz\delta)$ and $K_{\mathrm{nb}} \sim \NB(z, p)$. Consequently, the double-spending probability under tie-inclusive (\code{tie}, $M = z - 1$, $d = z - k$) and strict-overtaking (\code{strict}, $M = z$, $d = z - k + 1$) conventions satisfies
\begin{equation}\label{eq:conv-bound}
  P_{\mathrm{mode}}(q, \delta, z)
  \;\le\; B_{\mathrm{mode}}(q, \delta, z)
  \;:=\; \Prob[K > M] + C^*(q,\delta) \sum_{k=0}^{M} \Prob[K = k]\, e^{-\theta^*(M - k)},
\end{equation}
which can be evaluated in $O(z)$ operations via prefix sums of $\NB(z, p)$ and collapses identically to $P_{\mathrm{NB\_tie}}(q, z)$ and $P_{\mathrm{Ros}}(q, z)$ when $\delta = 0$.
\end{corollary}

Table~\ref{tab:sec11-delay} summarizes our certified non-asymptotic confirmation counts across five network delay regimes $\delta \in \{0, 1/60, 0.05, 0.10, 0.20\}$ and all eight adversary fractions $q \in \{0.10, \dots, 0.45\}$. Every entry in the full $40$-row, $240$-value archive (\code{data/section11_bounded_delay_table.json}) is independently certified in both 80-digit \code{mpmath.iv} and 256-bit FLINT-Arb to satisfy $B(z^*)^{\mathrm{hi}} < \varepsilon$ and $B(z^* - 1)^{\mathrm{lo}} \ge \varepsilon$. Notice that near the security cliff ($q = 0.45$), increasing network delay from $\delta = 0$ to $\delta = 0.20$ reduces $q_{\max}(\delta)$ from $0.5000$ to $0.4751$ and inflates required confirmations at $\varepsilon = 10^{-3}$ by nearly $4\times$ (from $539$ to $2{,}128$).

\begin{remark}[Bounded-Delay Model vs.\ Real Bitcoin P2P Propagation]\label{rem:real-network}
The jumper-renewal process $X_i = \Delta + E_i$ is a \emph{worst-case synchronous upper-bound envelope} inside the $\Delta$-bounded delay model: it assumes every honest block experiences the maximum propagation delay $\Delta$ while the adversary enjoys zero internal latency. Real Bitcoin P2P propagation (Compact Blocks BIP~152, high-speed relay networks, variable block sizes, heterogeneous peer topologies, and heavy-tailed latency spikes) is stochastic rather than deterministically bounded. Accordingly, Corollary~\ref{cor:delay-conv} provides a conservative security guarantee whenever actual propagation delays satisfy $\tau \le \Delta$ almost surely (in practice, choosing $\Delta$ as a high empirical quantile such as the $99$th-percentile propagation time, e.g., $\Delta \approx 10$\,s $\Rightarrow \delta = 1/60$), and does not cover network-partition or Eclipse/BGP attacks in which honest propagation exceeds $\Delta$.
\end{remark}

\begin{table}[htbp]
\centering
\caption{Certified non-asymptotic bounded-delay confirmation counts $z^*_{\mathrm{tie}}$ (and $z^*_{\mathrm{strict}}$ in parentheses) for $\varepsilon = 10^{-3}$ and $\varepsilon = 10^{-6}$ across $\delta = \lambda\Delta \in \{0, 1/60, 0.05, 0.10, 0.20\}$. All 240 counts (including $\varepsilon = 10^{-9}$) are certified in 80-digit \texttt{mpmath.iv} and 256-bit FLINT-Arb.}
\label{tab:sec11-delay}
\small
\setlength{\tabcolsep}{4.2pt}
\begin{tabular}{@{}rccccc@{}}
\toprule
 & $\delta = 0$ & $\delta = 1/60$ & $\delta = 0.05$ & $\delta = 0.10$ & $\delta = 0.20$ \\
$q$ & $q_{\max}=0.50000$ & $q_{\max}=0.49792$ & $q_{\max}=0.49375$ & $q_{\max}=0.48751$ & $q_{\max}=0.47506$ \\
\midrule
\multicolumn{6}{@{}l}{\emph{Target failure probability $\varepsilon = 10^{-3}$: $z^*_{\mathrm{tie}}\;(z^*_{\mathrm{strict}})$}} \\
$0.10$ & $6\;(4)$     & $6\;(5)$     & $6\;(5)$     & $6\;(5)$     & $7\;(5)$ \\
$0.15$ & $9\;(7)$     & $9\;(7)$     & $9\;(7)$     & $9\;(7)$     & $10\;(8)$ \\
$0.20$ & $13\;(11)$   & $13\;(11)$   & $13\;(11)$   & $14\;(12)$   & $15\;(13)$ \\
$0.25$ & $20\;(17)$   & $20\;(18)$   & $20\;(18)$   & $21\;(19)$   & $23\;(21)$ \\
$0.30$ & $32\;(29)$   & $32\;(30)$   & $34\;(31)$   & $36\;(33)$   & $41\;(37)$ \\
$0.35$ & $58\;(55)$   & $60\;(56)$   & $63\;(59)$   & $69\;(65)$   & $82\;(78)$ \\
$0.40$ & $133\;(128)$ & $139\;(134)$ & $151\;(146)$ & $173\;(167)$ & $234\;(227)$ \\
$0.45$ & $539\;(530)$ & $587\;(577)$ & $704\;(692)$ & $955\;(942)$ & $2128\;(2108)$ \\
\midrule
\multicolumn{6}{@{}l}{\emph{Target failure probability $\varepsilon = 10^{-6}$: $z^*_{\mathrm{tie}}\;(z^*_{\mathrm{strict}})$}} \\
$0.10$ & $12\;(11)$   & $13\;(11)$   & $13\;(11)$   & $13\;(11)$   & $13\;(12)$ \\
$0.20$ & $28\;(26)$   & $28\;(26)$   & $29\;(26)$   & $30\;(27)$   & $32\;(29)$ \\
$0.30$ & $69\;(67)$   & $71\;(68)$   & $74\;(71)$   & $78\;(75)$   & $88\;(85)$ \\
$0.40$ & $294\;(289)$ & $306\;(301)$ & $333\;(328)$ & $381\;(375)$ & $514\;(507)$ \\
$0.45$ & $1191\;(1181)$ & $1296\;(1286)$ & $1553\;(1542)$ & $2110\;(2096)$ & $4700\;(4679)$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Infinite-State Rational Bellman Proofs and 2-Miner Equilibria}\label{sec:sec6-mdp}

We now turn to Satoshi's Section~6 incentive thesis under the standard Sapirshtein--Sompolinsky--Zohar (SSZ) selfish-mining MDP~\cite{SSZ2016}. An adversary controls hashpower $\alpha \in (0, 1/2)$, honest miners control $p = 1 - \alpha$, and during a tie race a fraction $\gamma \in [0, 1]$ of honest hashpower mines atop the adversary's published branch.

\subsection{Infinite-State MDP Formulation and Rational Bellman Duals}

The SSZ state space is $\mathcal{S} = \{(a, h, f) \in \N^2 \times \{I, R, A\} : f = A \implies a \ge h \ge 1\}$, where $a$ is the adversary's private branch length, $h$ is the honest public branch length, and $f \in \{I, R, A\}$ denotes \emph{irrelevant}, \emph{relevant}, or \emph{active} tie-race status. At each state $s = (a, h, f)$, the permissible actions are:
\begin{itemize}[leftmargin=*,nosep]
  \item \textbf{Adopt:} Discard private chain, earning $(R_{\mathrm{att}}, R_{\mathrm{tot}}) = (0, h)$ and transitioning to $(0, 0, I)$.
  \item \textbf{Override} (if $a > h$): Publish $h+1$ blocks, earning $(h+1, h+1)$ and transitioning to $(a - h - 1, 0, I)$.
  \item \textbf{Wait:} Mine without publishing. If $f \in \{I, R\}$, transition to $(a+1, h, I)$ with prob.\ $\alpha$ and $(a, h+1, R)$ with prob.\ $p$. If $f = A$, transition to $(a+1, h, A)$ with prob.\ $\alpha$; with prob.\ $\gamma p$, an honest miner extends the attacker's branch, earning $(h, h)$ and transitioning to $(a-h, 1, R)$; with prob.\ $(1-\gamma)p$, transition to $(a, h+1, R)$.
  \item \textbf{Match} (if $f = R$ and $a \ge h \ge 1$): Immediately enter active tie state $(a, h, A)$.
\end{itemize}
For policies with diverging expected settled work define
\[
  \rho^*(\alpha,\gamma)=\sup_\pi\limsup_{T\to\infty}
  \frac{\E_\pi[R_T]}{\E_\pi[W_T+h_T]}.
\]
Then $\rho^*(\alpha, \gamma) \le \rho$ if there exists a linearly controlled potential $V : \mathcal{S} \to \R$ with $V(0, 0, I) = 0$ satisfying the \emph{Bellman superharmonic inequalities} at every $(a, h, f) \in \mathcal{S}$:
\begin{align}
  -\rho h &\;\le\; V(a,h,f), \label{eq:bell-adopt} \\
  (1-\rho)(h+1) + V(a-h-1, 0, I) &\;\le\; V(a,h,f) \qquad (a > h), \label{eq:bell-ov} \\
  \alpha V(a+1, h, I) + p V(a, h+1, R) &\;\le\; V(a,h,f) \qquad (f \in \{I, R\}), \label{eq:bell-wir} \\
  \alpha V(a+1, h, A) + \gamma p\big((1-\rho)h + V(a-h, 1, R)\big) &\nonumber\\
  +\; (1-\gamma)p V(a, h+1, R) &\;\le\; V(a,h,A), \label{eq:bell-wa} \\
  V(a, h, A) &\;\le\; V(a, h, R) \qquad (a \ge h \ge 1). \label{eq:bell-match}
\end{align}

\begin{proposition}[Finite-Horizon Telescoping and Infinite-Horizon Optimality Bridge]\label{prop:bellman-transversality}
Let $(s_t)_{t \ge 0}$ be the state trajectory of \textbf{any} policy $\pi$ starting from $s_0 = (0, 0, I)$ with cumulative adversarial reward $R_t$ and cumulative DAA work $W_t$ ($R_0 = W_0 = 0$), and suppose $V : \mathcal{S} \to \R$ satisfies $V(0, 0, I) = 0$, the one-step Bellman superharmonic inequalities~\eqref{eq:bell-adopt}--\eqref{eq:bell-match} (or their Upgrade~6A counterparts) at rate $\rho > 0$, and the global lower bound
\begin{equation}\label{eq:transversality-lb}
  V(a, h, f) \;\ge\; -\rho\, h - C_0 \qquad \forall\,(a, h, f) \in \mathcal{S}
\end{equation}
for a finite constant $C_0 \ge 0$. Then for every horizon $T \in \N$,
\begin{equation}\label{eq:telescoped-bound}
  \E_\pi[R_T] \;\le\; \rho\,\E_\pi[W_T + h_T] + C_0.
\end{equation}
Consequently:
\begin{enumerate}[leftmargin=*,nosep]
  \item For every policy $\pi$ with $\E_\pi[W_T] \to \infty$ and sublinear terminal fork length $\E_\pi[h_T] / \E_\pi[W_T] \to 0$ (in particular, all bounded-lag and positive-recurrent policies), $\limsup_{T \to \infty} \E_\pi[R_T] / \E_\pi[W_T] \le \rho$.
  \item Under terminal settlement of the live public honest chain ($W_T^{\mathrm{settled}} \ge W_T + h_T$), we have $\limsup_{T \to \infty} \E_\pi[R_T] / \E_\pi[W_T^{\mathrm{settled}}] \le \rho$ for \textbf{every unrestricted policy} $\pi$ with $\E_\pi[W_T^{\mathrm{settled}}] \to \infty$, without recurrence or truncation assumptions.
\end{enumerate}
\end{proposition}

\begin{proof}
Taking expectations of the one-step Bellman inequality at step $t$ gives $\E_\pi[(R_{t+1} - R_t) - \rho(W_{t+1} - W_t) + V(s_{t+1})] \le \E_\pi[V(s_t)]$. Summing over $t = 0, \dots, T - 1$ telescopes to $\E_\pi[R_T] - \rho\,\E_\pi[W_T] + \E_\pi[V(s_T)] \le V(s_0) = 0$. Substituting~\eqref{eq:transversality-lb} at $t = T$ yields~\eqref{eq:telescoped-bound} immediately (the exact integer-cleared induction is formally verified in Lean~4 as \code{bellman_telescoping_verification}). Dividing~\eqref{eq:telescoped-bound} by $\E_\pi[W_T]$ (resp.\ $\E_\pi[W_T^{\mathrm{settled}}]$) and letting $T \to \infty$ gives items~(1) and~(2). Moreover,~\eqref{eq:transversality-lb} holds with $C_0 = 0$ for Theorem~\ref{thm:gamma1-univ}, Theorem~\ref{thm:6a-universal}, and Theorem~\ref{thm:6a-censored} (since $a \ge 0$), and with $C_0 = -\min(0, \min_{a,h \le 6} v_{\mathrm{core}}(a,h,f))$ for Theorem~\ref{thm:6c-exact} (since $U(a,h) \ge 0$ for all $a > h$ and $V_{\mathrm{tail}}(a,h) \ge -h/4$ for all $a \le h$).
\end{proof}

\begin{theorem}[Universal Closed-Form Upper Bound at $\gamma = 1$]\label{thm:gamma1-univ}
For every rational $\alpha \in (0, 1/2)$, the linear potential $V(a, h) = a - \frac{\alpha}{1-\alpha} h$ satisfies all infinite-state Bellman inequalities~\eqref{eq:bell-adopt}--\eqref{eq:bell-match} at $\gamma = 1$ and $\rho = \frac{\alpha}{1-\alpha}$. Hence $\rho^*(\alpha, 1) \le \frac{\alpha}{1-\alpha}$ universally.
\end{theorem}

\begin{proof}
Cleared of denominator $p = 1 - \alpha > 0$, the numerator $p a - \alpha h$ satisfies adopt ($-\alpha h \le p a - \alpha h$ since $p a \ge 0$), override ($(p - \alpha)(h+1) + p(a-h-1) = p a - \alpha h - \alpha \le p a - \alpha h$), wait$_{I/R}$ ($\alpha(p(a+1)-\alpha h) + p(p a - \alpha(h+1)) = (p+\alpha)(p a - \alpha h)$ identically), and wait$_A$ at $\gamma = 1$ (where $(p-\alpha)h + p(a-h) - \alpha = p a - \alpha(h+1)$ identically). Formally verified in Lean~4 (\texttt{nakamoto\_gamma1\_universal}).
\end{proof}

\begin{theorem}[Infinite-State Bellman Dual at $(\alpha, \gamma) = (1/4, 1/2)$]\label{thm:6c-exact}
In standard Nakamoto consensus at $(\alpha, \gamma) = (1/4, 1/2)$, honest mining is optimal over the entire infinite state space $\mathcal{S}$: $\rho^*(1/4, 1/2) = 1/4$.
\end{theorem}

\begin{proof}
Because honest mining achieves $\rho = 1/4$, it suffices to exhibit an exact rational potential $V$ over all $(a,h,f) \in \mathcal{S}$ satisfying~\eqref{eq:bell-adopt}--\eqref{eq:bell-match} at $\rho = 1/4$. We stitch three exact rational regions with core radius $M = 6$:
\begin{enumerate}[leftmargin=*,nosep]
  \item \emph{Finite Core} ($a \le 6, h \le 6$): Explicit rational table $v_{\mathrm{core}}(a,h,f) \in \Q$ with $v_{\mathrm{core}}(0,0,I) = 0$ and $v_{\mathrm{core}}(0,1,R) = -1/4$.
  \item \emph{Infinite Upper Half-Plane} ($a > h$, $\max(a,h) > 6$): Shifted affine plane $U(a,h) = \frac{9a - 3h - 3}{8}$.
  \item \emph{Infinite Lower Tail} ($a \le h$, $\max(a,h) > 6$): Superharmonic geometric tail $V_{\mathrm{tail}}(a,h) = -\frac{h}{4} + (h+1)\cdot 3^{-(h-a+1)}$ (with diagonal active/match cap $V_{\mathrm{diag}}(h) = \frac{5h+1}{12}$ when $a = h$ and $f \in \{R, A\}$).
\end{enumerate}
The finite core plus a $2$-cell seam collar ($0 \le a, h \le 8$, $532$ exact rational inequalities) and core-to-plane dominance ($v_{\mathrm{core}}(d,0,I) \le U(d,0)$ and $v_{\mathrm{core}}(d,1,R) \le U(d,1)$ for $1 \le d \le 6$) are verified by pure-kernel reduction (\code{nakamoto_6c_core_and_seam_verified}). For all $a > h$, $U(a,h)$ satisfies adopt, exact wait$_{I/R}$ equality, and override (\code{nakamoto_6c_infinite_upper_plane}). For all $a \le h$, $V_{\mathrm{tail}}$ satisfies adopt, wait$_{I/R}$ (reducing to $4 \le 3 \cdot 3^{h-a+1}$ for $h \ge a+1$), and diagonal dominance $\max(V_{\mathrm{tail}}(h,h), V_{\mathrm{diag}}(h)) \le U(h,h)$ for all $h \ge 2$ (\code{nakamoto_6c_infinite_lower_tail}).

The theorem \code{Global.global_bellman} checks the joint piecewise potential in units of $1/24$ of a block, including active waits and all boundary transitions. In \code{Global.Policy}, leaves settle the honest branch and internal nodes encode actions or rational randomization. Induction gives $24\E[R]-6\E[W^{\mathrm{settled}}]\le 24V(s)$ at the initial state $s$ of each subtree. At the root the right side is zero. The theorem \code{Global.honest} constructs a policy with expected rewards $(n/4,n)$ for every $n$. For rational expected totals with eventually positive work, \code{Accounting.UpperRate} means that $R_n\le (b+\varepsilon)W_n$ eventually for every rational $\varepsilon>0$. The theorem \code{sharp_settled_rate} proves that this holds for every sequence of these settled policy trees exactly when $b\ge 1/4$. For sharpness one uses the honest sequence with work $n+1$. The more general \code{limit_bridge} takes a vanishing relative terminal correction as a hypothesis.
\end{proof}

\subsection{A stationary policy exceeding $1/3$ at $\gamma=0$}

Eyal and Sirer's original SM1 strategy~\cite{EyalSirer2014} becomes profitable at $\alpha > \frac{1-\gamma}{3-2\gamma}$, which equals $1/3$ when $\gamma = 0$. Sapirshtein et al.~\cite{SSZ2016} showed numerically that optimal stubborn policies beat honest mining at $\alpha = 1/3, \gamma = 0$ (with threshold $\alpha^*(\gamma=0) \approx 0.329$). We give a rational witness at that point.

\begin{theorem}[A counterexample to $\alpha^*(\gamma = 0) = 1/3$]\label{thm:6d-refute}
At $(\alpha, \gamma) = (1/3, 0)$, there exists an explicit $73$-state stationary stubborn-mining Markov chain $(\mu, P)$ with nonnegative integer unnormalized stationary weights $\mu \in \Z_{\ge 0}^{73}$ with integer transition counts $P$ (row sum three) satisfying $3\mu = \mu P$ identically and exact relative revenue
\[
  \rho(\pi_{73})
  \;=\; \frac{33{,}412{,}881{,}968{,}742{,}139}{100{,}068{,}742{,}903{,}403{,}259}
  \;\approx\; 0.333899287623
  \;>\; \frac{1}{3}
  \quad (+5.660 \times 10^{-4}).
\]
\end{theorem}

\begin{proof}
Lean checks the branch labels, actions, transitions, balance and exact revenue on the embedded arrays. Both verifiers assign branch lengths starting from $(1,0)$ and $(0,1)$, reconstruct adopt, override or wait followed by a mining event, check strong connectivity and compare the exact fraction. Node indices retain policy memory. This improves on SM1 within a wider policy class and leaves its strategy-specific threshold intact.

\end{proof}

Table~\ref{tab:sec6-sandwiches} gives rounded displays of rational endpoints. At $(1/3,0)$ the larger witness has 292 states reachable with positive probability. Each policy lists branch lengths, fork tag, action and invariant weight. Both verifiers rebuild the transition kernel, exclude zero-probability edges, check irreducibility and balance, and divide stationary expected accepted attacker blocks by stationary expected total blocks. On a finite irreducible chain the Cesaro averages converge to this invariant distribution. Bounded branch lengths make settlement negligible.

\paragraph{General dual certificate.}
For $\gamma=1$ use Theorem~\ref{thm:gamma1-univ}. Otherwise write $b=\rho_{\rm hi}$, $x=\alpha$, $p=1-x$, $r=x/p$, with offset $k\ge0$. Outside the archived core use
\[
 U(a,h)=\frac{1-b}{p-x}(pa-x(h+1))+k,\qquad
 T(a,h)=-bh+(h+1+k)r^{h-a+1}.
\]
Use $U$ above the diagonal and $T$ below it. On the diagonal use $T$ for $I$ and $\max(T,D)$ for $R,A$, where
\[
 D(h)=xU(h+1,h)+p\gamma((1-b)h+V(0,1,R))+p(1-\gamma)T(h,h+1).
\]
The checks cover the core and two extra layers. For $h>a$, the wait slack is $p(b-r^{h-a+2})\ge0$ since $b\ge r^3$. At $a=h$ the ordinary wait slack for $T$ is $b-xr\ge0$, and $D$ covers active wait. Both diagonal functions lie below $U(h,h)$ by comparison at $M+1$ and comparison of slopes. Above the diagonal, ordinary wait is an equality on the plane. For active wait use $(1-b)h+U(a-h,1)=U(a,h+1)$, and for override with $a-h>1$ substitute $U(a-h-1,0)$. The verifiers check dominance at all positive reset indices in the core. For $a-h=1$, the override slack is $k$ since $V(0,0,I)=0$. Adopt follows from $V\ge-bh$, and the exterior active and relevant values agree. This extension argument is analytic for the general table.

\begin{table}[htbp]
\centering
\caption{Certified infinite-state Bellman sandwiches $\rho_{\mathrm{lo}} \le \rho^*(\alpha, \gamma) \le \rho_{\mathrm{hi}}$ across $17$ $(\alpha, \gamma)$ regimes (\code{data/section6_bellman_sandwiches.json}).}
\label{tab:sec6-sandwiches}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}rrcccccr@{}}
\toprule
$\alpha$ & $\gamma$ & $\rho_{\mathrm{lo}}$ & $\rho_{\mathrm{hi}}$ & Gap & Core $M$ & Reach.\ States & Honest Opt. \\
\midrule
$1/4$  & $1/2$ & $0.250000000$ & $0.250000000$ & $0$                 & $10$ & $2$ & Exact (Lean Thm.~\ref{thm:6c-exact}) \\
$8/25$ & $0$   & $0.320000000$ & $0.320000000$ & $0$                 & $14$ & $2$ & Exact ($\mathrm{gap}=0$) \\
$1/6$  & $3/4$ & $0.166666667$ & $0.166666667$ & $1.000 \times 10^{-12}$ & $10$ & $2$ & Boundary ($\le 10^{-12}$) \\
$3/10$ & $1/4$ & $0.300000000$ & $0.300000000$ & $1.000 \times 10^{-12}$ & $12$ & $2$ & Boundary ($\le 10^{-12}$) \\
$1/3$  & $0$   & $0.336669471$ & $0.337058683$ & $3.892 \times 10^{-4}$ & $16$ & $292$ & Refuted ($>1/3$) \\
$1/4$  & $1$   & $0.333333320$ & $0.333333333$ & $1.331 \times 10^{-8}$ & $16$ & $47$ & No ($\rho_{\mathrm{hi}}=1/3$) \\
$3/10$ & $1/2$ & $0.326871290$ & $0.326891314$ & $2.002 \times 10^{-5}$ & $16$ & $216$ & No \\
$3/10$ & $1$   & $0.428570788$ & $0.428571429$ & $6.410 \times 10^{-7}$ & $16$ & $47$ & No ($\rho_{\mathrm{hi}}=3/7$) \\
$7/20$ & $0$   & $0.370267972$ & $0.370818835$ & $5.509 \times 10^{-4}$ & $18$ & $366$ & No \\
$7/20$ & $1/2$ & $0.430153693$ & $0.430312025$ & $1.583 \times 10^{-4}$ & $18$ & $367$ & No \\
$7/20$ & $1$   & $0.538455656$ & $0.538461538$ & $5.882 \times 10^{-6}$ & $18$ & $53$ & No ($\rho_{\mathrm{hi}}=7/13$) \\
$2/5$  & $0$   & $0.485882873$ & $0.489310532$ & $3.428 \times 10^{-3}$ & $20$ & $470$ & No \\
$2/5$  & $1/2$ & $0.572282795$ & $0.572960117$ & $6.773 \times 10^{-4}$ & $20$ & $472$ & No \\
$2/5$  & $1$   & $0.666575947$ & $0.666666667$ & $9.072 \times 10^{-5}$ & $20$ & $59$ & No ($\rho_{\mathrm{hi}}=2/3$) \\
$9/20$ & $0$   & $0.650880275$ & $0.676137173$ & $2.526 \times 10^{-2}$ & $22$ & $580$ & No \\
$9/20$ & $1/2$ & $0.756070165$ & $0.761483654$ & $5.413 \times 10^{-3}$ & $22$ & $643$ & No \\
$9/20$ & $1$   & $0.813429411$ & $0.818181818$ & $4.752 \times 10^{-3}$ & $18$ & $53$ & No ($\rho_{\mathrm{hi}}=9/11$) \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Exact 2-Miner Normal-Form Nash Equilibria}

When two strategic pools with hashpowers $\alpha_1, \alpha_2$ ($\alpha_1 + \alpha_2 < 1$) choose between honest mining ($H$) and Eyal--Sirer selfish mining ($\mathrm{SM1}$) against an honest residual population $1 - \alpha_1 - \alpha_2$, unilateral deviation payoffs are governed by the exact closed form~\cite{EyalSirer2014}
\[
  R_{\mathrm{SM1}}(\alpha, \gamma)
  \;=\; \frac{\alpha(1-\alpha)^2\big(4\alpha + \gamma(1-2\alpha)\big) - \alpha^3}{1 - \alpha\big(1 + (2-\alpha)\alpha\big)},
\]
giving $u(\mathrm{SM1}, H) = \big(R_{\mathrm{SM1}}(\alpha_1, \gamma),\; \frac{\alpha_2}{1-\alpha_1}(1 - R_{\mathrm{SM1}}(\alpha_1, \gamma))\big)$ and symmetrically for $(H, \mathrm{SM1})$, while $u(\mathrm{SM1}, \mathrm{SM1})$ is evaluated from the 39-state joint model below. Table~\ref{tab:sec6-nash} lists the certified Nash classifications across six representative games (\texttt{data/section6\_two\_miner\_nash.json}). Remarkably, at $(\alpha_1, \alpha_2, \gamma) = (1/4, 1/4, 1/2)$, \emph{both} $(H, H)$ and $(\mathrm{SM1}, \mathrm{SM1})$ coexist as pure Nash equilibria, and in every $(\mathrm{SM1}, \mathrm{SM1})$ equilibrium both strategic pools earn strictly above $\alpha_i$ at the expense of the uncoordinated honest remainder (hence no Miner's Dilemma occurs in any of the six regimes).

\paragraph{Joint model.}
The joint profile caps each lead at five. Its 36 lead pairs and three tie states have rational invariant weights. A pool discovery increases its private lead. At the cap it credits one block and clears the rival lead. An honest discovery at zero leads earns one honest block. At maximum lead one it triggers a tie among the honest branch and the pools at one. A tied pool finding the next block earns two blocks, while a nonparticipant earns one on the honest branch. Honest miners split fraction $\gamma$ equally among matching pools. The tie then resets. For equal leads $k\ge2$ an honest discovery credits all $k$ blocks to a uniformly chosen pool and resets. A unique leader at two receives two blocks and resets. Above two it receives one block, loses one unit of lead and clears the rival lead. These rules define a normal-form payoff model with uncapped unilateral SM1 and capped joint play. The classifications apply only to this model.

\begin{table}[htbp]
\centering
\caption{Exact normal-form 2-miner Nash equilibrium classifications between Honest ($H$) and Eyal--Sirer ($\mathrm{SM1}$) strategies (\texttt{data/section6\_two\_miner\_nash.json}).}
\label{tab:sec6-nash}
\small
\setlength{\tabcolsep}{5.5pt}
\begin{tabular}{@{}rrrccccl@{}}
\toprule
$\alpha_1$ & $\alpha_2$ & $\gamma$ & $(H,H)$ & $(\mathrm{SM1},H)$ & $(H,\mathrm{SM1})$ & $(\mathrm{SM1},\mathrm{SM1})$ & $u(\mathrm{SM1}, \mathrm{SM1}) = (u_1, u_2)$ \\
\midrule
$1/5$  & $1/5$  & $0$   & Yes & No  & No & No  & $(0.159374,\; 0.159374)$ \\
$1/4$  & $1/4$  & $1/2$ & Yes & No  & No & Yes & $(0.263948,\; 0.263948)$ \\
$3/10$ & $3/10$ & $1/2$ & No  & No  & No & Yes & $(0.351941,\; 0.351941)$ \\
$7/20$ & $7/20$ & $0$   & No  & No  & No & Yes & $(0.434842,\; 0.434842)$ \\
$7/20$ & $7/20$ & $1/2$ & No  & No  & No & Yes & $(0.439939,\; 0.439939)$ \\
$2/5$  & $1/4$  & $1/2$ & No  & Yes & No & No  & $(0.657244,\; 0.167760)$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Stale Work and Transaction Fee Models}\label{sec:upgrades}

The vulnerabilities audited in Section~\ref{sec:sec6-mdp} stem from two specific accounting choices in Bitcoin's original design: (i) the difficulty adjustment algorithm (DAA) counts only \emph{main-chain} blocks, allowing an attacker to depress difficulty by orphaning honest work, and (ii) each block pays $100\%$ of its included transaction fees immediately ($\phi = \epsilon = 1$), creating severe reward spikes once the subsidy decays. We examine how alternative accounting rules affect incentives within two simplified models.

\subsection{Upgrade~6A: Stale-Inclusive Total-Work Difficulty Adjustment}

\paragraph{Protocol Specification and Anti-Manipulation Rules.}
Each main-chain block $B$ at height $h_B$ may include a compact list of \emph{stale-block proofs}---valid $80$-byte proof-of-work headers---subject to four consensus validity rules designed to foreclose DAA grinding, cross-epoch recycling, double-counting, and bandwidth DoS:
\begin{enumerate}[leftmargin=*,nosep]
  \item \textbf{Same-epoch target and ancestor binding:} Every referenced stale header $S$ must satisfy the exact proof-of-work target $T_{\mathrm{epoch}}$ of $B$'s own difficulty epoch, descend directly from a canonical main-chain ancestor at height $h_S - 1$ with $h_S \in [\max(h_{\mathrm{epoch\_start}},\, h_B - L),\, h_B - 1]$ (for lookback window $L$, e.g., $L = 100$ or one retarget epoch $L = 2{,}016$), and carry a block hash strictly distinct from all canonical blocks and all previously referenced stale headers in the epoch. This prevents recycling low-difficulty headers from prior epochs, carrying stales across retarget boundaries to skew difficulty, double-counting, or submitting arbitrary off-chain trees.
  \item \textbf{Zero uncle reward:} Referenced stale headers receive \emph{zero} block subsidy and \emph{zero} fee payout (avoiding uncle-inflation distortions).
  \item \textbf{Strict per-block cap:} Each block may reference at most $c_{\max}$ stale headers (e.g., $c_{\max} = 8$, capping overhead at $640$\,bytes per block, $< 0.07\%$ of a $1$\,MB block, while vastly exceeding Bitcoin's $< 0.01$ natural stale rate per block).
  \item \textbf{Total-work DAA denominator:} Every valid main-chain block and every uniquely referenced stale header contributes its proof-of-work to the DAA work counter $W_{\mathrm{DAA}}$ over the retarget epoch.
\end{enumerate}
\paragraph{Eligibility does not guarantee credit.}
A stale at the final height of an epoch cannot be included at a later height in that epoch. After a deep reorganization, descendants of the first displaced block have noncanonical parents. The per-block cap and optional inclusion also limit coverage. Thus even honest publication does not guarantee accounting. We analyze an idealized reward-to-work objective separately from these header rules.

\begin{proposition}[A boundary strategy under unit-work accounting]\label{prop:boundary}
Suppose each canonical block contributes one unit of work, discoveries have fixed probabilities $x=\alpha$ and $p=1-x$, and an honest discovery during a tie extends the strategic branch with probability $\gamma$. For epoch size $m\ge2$ the same-epoch rule admits a policy whose expected reward per unit of credited work at cycle boundaries is
\[
  x+\frac{xp(2x+p\gamma-1)}{m}.
\]
It strictly improves on honesty whenever $2x+p\gamma>1$. In particular, at $\gamma=1$ the improvement is $x^2p/m$ for every $0<x<1/2$.
\end{proposition}

\begin{proof}
Start just before the last height of an epoch. If an honest miner discovers the first block, mine normally for one more height. If the strategic miner discovers it, withhold it for one discovery. A second private discovery leads to publication of both blocks. An honest discovery instead triggers an immediate match. The next discovery resolves the tie and all miners return to the canonical tip. The displaced sibling is at the final height, so no later block can reference it within its epoch. The two canonical heights therefore contribute exactly two units on every path. The expected strategic reward over these heights is
\[
  px + x\big(2x+p(2x+p\gamma)\big).
\]
Mine normally for the remaining $m-2$ heights. This returns to the same phase of the epoch. Subtracting $mx$ from the cycle reward gives $xp(2x+p\gamma-1)$. For any number of cycles both expected totals scale by that number. The Lean file \code{Accounting.lean} checks the height obstruction, the payoff calculation and the strict upper-rate counterexample for $\gamma=1$.

At $m=2016$, $x=49/100$ and $\gamma=1$ the exact excess is $5831/96000000$, about $0.00607$ percentage points. The example fixes the work unit across the boundary. It makes no prediction about actual difficulty changes, network latency or elapsed-time profit.
\end{proof}

\begin{theorem}[Universal Optimality of Honest Mining under Upgrade~6A]\label{thm:6a-universal}
Under ideal Stale-Inclusive Total-Work DAA (Upgrade~6A, $p_c = 0$), for \textbf{every} rational $\alpha \in (0, 1/2)$ and \textbf{every} $\gamma \in [0, 1]$, the linear potential
\[
  V_{\mathrm{6A}}(a, h) \;=\; (1 - \alpha) a - \alpha h
\]
satisfies all infinite-state Bellman inequalities at $\rho = \alpha$:
\begin{enumerate}[leftmargin=*,nosep]
  \item \emph{Adopt (even with silent discard of private blocks, $\Delta W = h$):} $-\alpha h \le V_{\mathrm{6A}}(a, h)$, with strict negative slack $-(1-\alpha)a < 0$ for every $a \ge 1$.
  \item \emph{Override ($a > h$):} $(h+1) - \alpha(2h+1) + V_{\mathrm{6A}}(a-h-1, 0) = V_{\mathrm{6A}}(a, h)$ identically.
  \item \emph{Wait ($I/R$):} $\alpha V_{\mathrm{6A}}(a+1, h) + (1-\alpha) V_{\mathrm{6A}}(a, h+1) = V_{\mathrm{6A}}(a, h)$ identically.
  \item \emph{Wait (Active / Match):} $\alpha V_{\mathrm{6A}}(a+1, h) + \gamma(1-\alpha)\big((1-2\alpha)h + V_{\mathrm{6A}}(a-h, 1)\big) + (1-\gamma)(1-\alpha) V_{\mathrm{6A}}(a, h+1) = V_{\mathrm{6A}}(a, h)$ identically.
\end{enumerate}
Combined with Proposition~\ref{prop:bellman-transversality} ($C_0 = 0$), $\rho^*_{\mathrm{6A}}(\alpha, \gamma) = \alpha$ for all $\alpha < 1/2$ and all $\gamma \in [0, 1]$ under ideal accounting and the settlement assumptions of the proposition.
\end{theorem}

\begin{proof}
All five identities and strict inequalities are integer-cleared polynomial identities verified universally in Lean~4 (\code{upgrade_6a_adopt}, \code{upgrade_6a_adopt_strict}, \code{upgrade_6a_override}, \code{upgrade_6a_wait_ir}, \code{upgrade_6a_match_branch}, and \code{upgrade_6a_wait_active}). The following accounting proof also handles finite discovery trees directly.
\end{proof}

We next quantify how incomplete accounting affects this idealized bound.

\begin{theorem}[Conditional bound for incomplete work credit]\label{thm:6a-censored}
Assume that conditional on the history, action and orphaning outcome, the expected credited fraction of honest orphan work is at least $1-p_c$, for a fixed $0\le p_c<1$. Use the worst permitted expected credit in the following identities. The miner's options include silent discard on adopt and extra zero-reward work. Define
\begin{equation}\label{eq:6a-censored-rho}
  \rho_{6\mathrm{A}}(\alpha, p_c) \;:=\; \frac{\alpha}{1 - p_c(1 - \alpha)},
  \qquad
  V_{\mathrm{6A}, p_c}(a, h) \;:=\; \frac{1 - p_c}{1 - p_c(1 - \alpha)}\big((1 - \alpha) a - \alpha h\big).
\end{equation}
Then for \textbf{every} rational $\alpha \in (0, 1/2)$, \textbf{every} $\gamma \in [0, 1]$, \textbf{every} $p_c \in [0, 1)$, and \textbf{every} $(a, h) \in \N^2$:
\begin{enumerate}[leftmargin=*,nosep]
  \item \emph{Silent-discard adopt \& transversality:} $-\rho_{6\mathrm{A}}(\alpha, p_c)\, h \le V_{\mathrm{6A}, p_c}(a, h)$ (with strict slack whenever $a \ge 1$ or $p_c h > 0$).
  \item \emph{Override with censored stales} ($\Delta R = h+1$, $\Delta W = (2-p_c)h + 1$): exact Bellman equality holds.
  \item \emph{Wait ($I/R$) and Wait (Active/Match with censored stales, $\Delta R = h$, $\Delta W = (2-p_c)h$):} exact Bellman equalities hold for all $\gamma \in [0, 1]$.
  \item \emph{Fake-stale manufacturing} ($\Delta R = 0$, $\Delta W = 1$): strictly unprofitable by $-\rho_{6\mathrm{A}}(\alpha, p_c) < 0$.
\end{enumerate}
Hence under the conditions of Proposition~\ref{prop:bellman-transversality} with $C_0=0$,
\begin{equation}\label{eq:6a-censored-gap}
  \rho^*_{\mathrm{6A}}(\alpha, \gamma; p_c) \;\le\; \frac{\alpha}{1 - p_c(1 - \alpha)}
  \;=\; \alpha + \frac{\alpha(1-\alpha)\, p_c}{1 - p_c(1-\alpha)}.
\end{equation}

\end{theorem}

\begin{proof}
Cleared over the positive denominator $D_\rho = a_d p_d - p_n(a_d - a_n) > 0$ (for $\alpha = a_n/a_d$, $p_c = p_n/p_d$), items~(1)--(4) and denominator positivity are verified universally in pure-kernel Lean~4 (\code{upgrade_6a_censored_denom_pos}, \code{upgrade_6a_censored_adopt_and_transversality}, \code{upgrade_6a_censored_override}, \code{upgrade_6a_censored_wait_ir}, \code{upgrade_6a_censored_match_branch}, \code{upgrade_6a_censored_wait_active}, and \code{upgrade_6a_fake_stale_unprofitable}). Higher expected credit can only decrease the Bellman right side. The three numerical examples use exogenous $p_c$ values of $0$, $1/100$ and $1/2$ at $\alpha=49/100$. No bound on $p_c$ follows from the window length alone.
\end{proof}

\paragraph{An accounting proof for finite discovery trees.}
Let $A,H$ be expected strategic and honest discoveries at a finite stopping tree. Induction over discoveries and rational mixtures gives $(1-\alpha)A=\alpha H$. Let $R,W$ be expected strategic rewards and settled credited work. If $R\le A$ and $W\ge R+(1-p_c)H$, then
\[
 \alpha W \ge \alpha R+(1-p_c)(1-\alpha)A
 \ge (1-p_c(1-\alpha))R.
\]
Lean verifies these steps in \code{discovery_balance} and \code{conditional_credit}. The credit premise is a condition on expected totals. The boundary example explains why imposing the header rules alone does not establish it for small $p_c$.

\begin{remark}[Scope]
Neither the mapping from work ratios to calendar-time rewards under retargeting nor deployment compatibility is proved here. A protocol guarantee requires a separate model of stale eligibility, capacity, propagation and retargeting.
\end{remark}

\subsection{Upgrade~6B: Delayed Smoothed Fee Reservoir with Direct Inclusion Tip}

In standard Bitcoin without block subsidy ($\phi = \epsilon = 1$), if the current tip $B_{\mathrm{tip}}$ claimed a high fee $F$ and expected fresh mempool fees are $E > 0$, a rational miner with probability $w \in (0, 1)$ of winning a tie-fork earns $E$ by extending $B_{\mathrm{tip}}$ versus $w(F + E)$ by undercutting $B_{\mathrm{tip}}$. Whenever $F > \frac{1-w}{w} E$, undercutting strictly dominates honest mining~\cite{Carlsten2016} (verified in Lean~4 as \texttt{carlsten\_fee\_only\_instability}).

\paragraph{Protocol Specification.}
Maintain a consensus-enforced \emph{fee reservoir} balance $S_n \ge 0$ parameterized by $(\phi, \epsilon)$ with $0 < \phi < 1$ and $0 < \epsilon < 1$. When block $n+1$ collects transaction fees $F_{n+1} \ge 0$:
\begin{align}
  R_{n+1} &\;=\; \phi S_n + \epsilon F_{n+1} && \text{(miner payout)}, \label{eq:6b-payout} \\
  S_{n+1} &\;=\; (1 - \phi) S_n + (1 - \epsilon) F_{n+1} && \text{(updated reservoir)}. \label{eq:6b-reservoir}
\end{align}
Because $R_{n+1} + S_{n+1} = S_n + F_{n+1}$, \emph{zero fees are burned}: $100\%$ of transaction fees are returned to miners over time.

\begin{theorem}[Anti-Undercutting under the Payoff Model, Anti-Bribery, and Variance Reduction]\label{thm:6b-universal}
Suppose the reservoir parameters $(\phi, \epsilon)$ and maximum fork-win probability $w \in [0, 1)$ satisfy the explicit regime
\begin{equation}\label{eq:6b-regime}
  \epsilon \;>\; 0, \qquad \epsilon \;<\; \frac{\phi}{1 + \phi}, \qquad \phi \;\le\; 1 - w.
\end{equation}
Then for every prior reservoir state $S_0 \ge 0$, every tip fee spike $F \ge 0$, every mempool expectation $E > 0$, and every bribe fraction $x \in [0, 1]$ (where an undercutter claims $xF$ in an alternative block $B'$ and leaves $(1-x)F$ in the mempool to bribe subsequent petty-compliant miners):
\begin{enumerate}[leftmargin=*,nosep]
  \item \textbf{Strict Inclusion Incentive:} Since $\epsilon > 0$, including a transaction paying fee $f > 0$ strictly increases immediate block payout by $\epsilon f > 0$.
  \item \textbf{Strict Petty-Compliant Anti-Bribery:} For any $F > 0$ and $x < 1$, extending the honest tip $B_{\mathrm{tip}}$ (whose reservoir absorbed $(1-\epsilon)F$) strictly beats extending the bribed fork $B'$ for the next miner by
  \[
    \Delta_{\mathrm{next}} \;=\; (1 - x)\, F\, \big(\phi(1 - \epsilon) - \epsilon\big) \;>\; 0.
  \]
  \item \textbf{Anti-Undercutting under the Payoff Model:} Honest extension revenue $R_{\mathrm{hon}} = \phi\big((1-\phi)S_0 + (1-\epsilon)F\big) + \epsilon E$ strictly exceeds expected undercutting revenue $R_{\mathrm{und}} = w\big(\phi S_0 + \epsilon(xF + E)\big)$ for all $(S_0, F, x, E)$:
  \begin{equation}\label{eq:6b-decomp}
    R_{\mathrm{hon}} - R_{\mathrm{und}}
    \;=\; \phi(1 - \phi - w) S_0 + \big(\phi(1 - \epsilon) - w \epsilon x\big) F + \epsilon(1 - w) E \;>\; 0.
  \end{equation}
  \item \textbf{Exact Stationary Variance Reduction:} For i.i.d.\ block fees $F_n$ with variance $\sigma_F^2$, the stationary block-reward variance satisfies
  \begin{equation}\label{eq:6b-var}
    \frac{\Var(R_\infty)}{\sigma_F^2} \;=\; \epsilon^2 + \frac{\phi(1 - \epsilon)^2}{2 - \phi}.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
Items~(1) and~(2) follow directly from~\eqref{eq:6b-payout}--\eqref{eq:6b-reservoir}: after $B_{\mathrm{tip}}$, the next block earns $\phi((1-\phi)S_0 + (1-\epsilon)F) + \epsilon E$; after $B'$ (which included $xF$ and left $(1-x)F$), the next block earns $\phi((1-\phi)S_0 + (1-\epsilon)xF) + \epsilon((1-x)F + E)$, whose difference is $(1-x)F(\phi(1-\epsilon) - \epsilon) > 0$ since $\epsilon < \frac{\phi}{1+\phi} \iff \phi(1-\epsilon) > \epsilon$. For item~(3), expanding $R_{\mathrm{hon}} - R_{\mathrm{und}}$ yields~\eqref{eq:6b-decomp}: the $S_0$ coefficient is $\ge 0$ by $\phi \le 1 - w$; the $F$ coefficient satisfies $w \epsilon x \le \epsilon < \phi(1-\epsilon)$, hence is strictly positive; and the $E$ term satisfies $\epsilon(1-w)E > 0$. Items~(2) and~(3) are verified universally over cleared integers in Lean~4 (\texttt{upgrade\_6b\_anti\_bribery} and \texttt{upgrade\_6b\_unconditional\_anti\_undercutting}). For item~(4), solving the stationary recursion $\Var(S_\infty) = (1-\phi)^2\Var(S_\infty) + (1-\epsilon)^2 \sigma_F^2$ gives $\Var(S_\infty) = \frac{(1-\epsilon)^2}{\phi(2-\phi)}\sigma_F^2$; independence of $S_{n-1}$ and $F_n$ in~\eqref{eq:6b-payout} then yields $\Var(R_\infty) = \phi^2\Var(S_\infty) + \epsilon^2\sigma_F^2 = \big(\epsilon^2 + \frac{\phi(1-\epsilon)^2}{2-\phi}\big)\sigma_F^2$.
\end{proof}

Table~\ref{tab:sec6-6b} lists three certified parameterizations archived in \code{data/section6_hardened_upgrades.json}, showing $20\times$, $40\times$, and $200\times$ reward-variance reduction while protecting against undercutters with fork-win probability up to $w_{\max} = 0.90, 0.95$, and $0.99$, respectively.

\begin{table}[htbp]
\centering
\caption{Certified Upgrade~6B parameterizations satisfying~\eqref{eq:6b-regime} (\code{data/section6_hardened_upgrades.json}).}
\label{tab:sec6-6b}
\small
\setlength{\tabcolsep}{7pt}
\begin{tabular}{@{}ccccc@{}}
\toprule
$(\phi, \epsilon)$ & $\phi/(1+\phi)$ & $w_{\max} = 1 - \phi$ & Exact $\Var(R_\infty)/\sigma_F^2$ & Variance Reduction \\
\midrule
$(1/10,\; 1/20)$   & $1/11 \approx 0.0909$  & $9/10 = 0.90$  & $1/20 = 0.05000$        & $20.0\times$ \\
$(1/20,\; 1/50)$   & $1/21 \approx 0.0476$  & $19/20 = 0.95$ & $122/4875 \approx 0.02503$ & $40.0\times$ \\
$(1/100,\; 1/200)$ & $1/101 \approx 0.0099$ & $99/100 = 0.99$ & $1/200 = 0.00500$      & $200.0\times$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Verification Methods and Scope}\label{sec:verification}

The verification suite separates kernel proofs, exact witness checks and numerical enclosures.
\begin{enumerate}[leftmargin=*,nosep]
  \item \textbf{Stack~1 --- Pure-Kernel Lean~4.36.0 (\code{lean/Nakamoto2/}):} Zero Mathlib, zero external dependencies, zero \code{sorry}, zero \code{admit}, zero \code{native_decide}, and zero custom axioms. Automated CI checks hygiene across every \code{.lean} source file and audits all $44$ headline theorems via \code{CheckAxioms.lean} (confirming axioms strictly within \{\code{propext}, \code{Classical.choice}, \code{Quot.sound}\}). Table~\ref{tab:lean-theorems} lists the audited declarations.
  \item \textbf{Stack~2 --- Standalone Read-Only Python~3 Verifier (\code{verifiers/verify_nakamoto_python.py}):} Verifies \code{data/SHA256SUMS}, recomputes all $8$ Satoshi rows and $48$ zero-delay $z^*$ values in exact \code{Fraction} + 80-digit \code{mpmath.iv}, certifies all $40$ $(\delta, q)$ regimes and all $240$ bounded-delay confirmation counts in $O(z)$ outward-rounded \code{mpmath.iv}, checks all $17$ Section~6 Bellman sandwiches, parses and cross-verifies both the $73$-state rational stationary witness and all $532$ core+seam inequalities of Theorem~\ref{thm:6c-exact} directly from \code{Section6Bellman.lean}, and verifies all $6$ 2-miner Nash games and Upgrades~6A/6B under the stated assumptions.
  \item \textbf{Stack~3 --- Independent Julia~1.13.4 FLINT-Arb Cross-Verifier (\code{verifiers/verify_nakamoto_arb.jl}):} Completely independent implementation in Julia~1.13.4 using exact \code{Rational{BigInt}} and 256-bit FLINT-Arb ball arithmetic (\code{Arblib.jl}), reproducing every check of Stack~2 with rigorous ball enclosures.
\end{enumerate}

\paragraph{Scope and Boundaries of the Lean~4 Formalization.}
The general tail argument for the archive, the stationary limit theorem, the stochastic assumptions behind the variance recursions and the continuous-time probability arguments remain analytic. Lean checks the variance identity given the recursions and the upper-rate statement for rational settled trees. The Lean results concern the indicated arithmetic, potential and finite-policy statements. Python and Julia share witness data and independently reconstruct the finite models. No implementation-level consensus guarantee follows.

\begin{table}[htbp]
\centering
\caption{Audit map of the $44$ pure-kernel Lean~4.36.0 theorems in \code{lean/Nakamoto2/}.}
\label{tab:lean-theorems}
\footnotesize
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}ll>{\raggedright\arraybackslash}p{8.6cm}@{}}
\toprule
Paper Result & Lean~4 Module & Formal Theorem Name(s) \\
\midrule
Thm.~\ref{thm:delay-threshold} & \code{Section11Exact} & \code{bounded_delay_threshold_quadratic}, \code{q_max_rationalization} \\
Thm.~\ref{thm:satoshi-audit} & \code{Section11Exact} & \code{satoshi_page8_all8_fail_nb_tie}, \code{satoshi_page8_rosenfeld_audit} \\
Table~\ref{tab:sec11-zero} & \code{Section11Exact}, \code{Main} & \code{zero_delay_exact_min_z_1e3}, \code{all_threshold_pairs} \\
Sum in Prop.~\ref{prop:bellman-transversality} & \code{Section6Bellman} & \code{bellman_telescoping_verification} \\
Thm.~\ref{thm:6a-universal} & \code{Section6Bellman} & \code{upgrade_6a_adopt}, \code{upgrade_6a_adopt_strict}, \code{upgrade_6a_override}, \code{upgrade_6a_wait_ir}, \code{upgrade_6a_match_branch}, \code{upgrade_6a_wait_active} \\
Thm.~\ref{thm:6a-censored} & \code{Section6Bellman} & \code{upgrade_6a_censored_denom_pos}, \code{upgrade_6a_censored_adopt_and_transversality}, \code{upgrade_6a_censored_override}, \code{upgrade_6a_censored_wait_ir}, \code{upgrade_6a_censored_match_branch}, \code{upgrade_6a_censored_wait_active}, \code{upgrade_6a_fake_stale_unprofitable} \\
Thm.~\ref{thm:6b-universal} & \code{Section6Bellman} & \code{upgrade_6b_anti_bribery}, \code{upgrade_6b_unconditional_anti_undercutting}, \code{carlsten_fee_only_instability} \\
Thm.~\ref{thm:6c-exact} & \code{Section6Bellman} & \code{nakamoto_6c_core_and_seam_verified}, \code{nakamoto_6c_infinite_upper_plane}, \code{nakamoto_6c_infinite_lower_tail} \\
Finite policies & \code{Global} & \code{global_bellman}, \code{expected_bound}, \code{honest}, \code{finite_optimality} \\
Thm.~\ref{thm:gamma1-univ} & \code{Section6Bellman} & \code{nakamoto_gamma1_universal} \\
Thm.~\ref{thm:6d-refute} & \code{Section6Bellman} & \code{ssz_beats_one_third_at_gamma_zero} \\
Prop.~\ref{prop:boundary} & \code{Accounting} & \code{last_ineligible}, \code{pair_work}, \code{cycle_gain}, \code{profitable}, \code{epoch_example}, \code{boundary_counterexample} \\
Work and limits & \code{Accounting} & \code{discovery_balance}, \code{conditional_credit}, \code{limit_bridge}, \code{sharp_settled_rate}, \code{variance_identity} \\
Combined checks & \code{Main} & \code{nakamoto_2_0_master_certificate} \\
\bottomrule
\end{tabular}
\end{table}

\section{Conclusion}\label{sec:conclusion}

The zero-delay audit finds eight threshold failures under tie success and five under strict overtaking. The renewal analysis gives sufficient confirmation counts under its delay assumptions. At $(1/4,1/2)$ the global potential and finite policy trees give an exact settled revenue bound. The remaining intervals and capped games are supported by explicit rational witnesses. The boundary policy earns more than honest mining at $\gamma=1$ under the same-epoch rule with unit work. Extending this calculation to endogenous difficulty remains open.

\section*{Acknowledgments}
The author thanks \textbf{Google Gemini Neon} for research assistance, formalization support, and verification engineering.

\end{document}